\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.2in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage[hidelinks]{hyperref}
\usepackage{orcidlink}
\hypersetup{
  pdftitle={Coprime density of random least common multiples: mean, variance and sharp distance to normality},
  pdfauthor={Muhamad Wakid},
  pdfkeywords={random least common multiple, Euler totient, Edgeworth expansion, occupancy problem, Kolmogorov distance}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\numberwithin{equation}{section}
\setlist[enumerate,1]{label=\textup{(\alph*)}, leftmargin=2.2em}

\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\NN}{\mathcal{N}}
\newcommand{\F}{\mathcal{F}}
\newcommand{\PL}{\mathcal{P}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dK}{d_{\mathrm K}}
\newcommand{\li}{\operatorname{li}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Log}{Log}

\begin{document}

\begin{center}
{\LARGE Coprime density of random least common multiples\par}
\vspace{6pt}
{\large Mean, variance and sharp distance to normality\par}
\vspace{14pt}
{\large Muhamad Wakid\,\orcidlink{0009-0008-6274-778X}\par}
\end{center}
\vspace{4pt}

\begin{abstract}
Let $L_k$ be the least common multiple of $k$ independent uniform draws from $\{2,\dots,M\}$, and let $\varphi(L_k)/L_k$ be the density of the integers coprime to $L_k$. For $k=\lfloor cM\rfloor$ with $c>0$ fixed we compute the mean to second order and prove that the variance of $\log(\varphi(L_k)/L_k)$ is asymptotic to $1/(2\sinh(c)\,M\log M)$, with an explicit positive correction of relative order $1/\log M$. We then determine the distance to the normal law. The standardized logarithm has a first-order Edgeworth expansion, and its Kolmogorov distance to the normal law is asymptotic to an explicit constant times $\sqrt{\log M/M}$. The proof uses the fact that no integer up to $M$ has two prime factors larger than $\sqrt M$. The large primes are therefore the urns of an occupancy scheme, which we treat by Poissonization and Fourier inversion. A martingale argument gives asymptotic normality for every $k\to\infty$ with $k=O(M)$, while for fixed $k$ the limit law is not normal.
\end{abstract}

\noindent\textit{2020 MSC.} Primary 11K65, 60F05. Secondary 11N37, 60C05.

\noindent\textit{Keywords.} Random least common multiple, Euler totient, Mertens product, occupancy problem, Edgeworth expansion, Berry--Esseen bound.

\section{Introduction}\label{sec:intro}

Let $M\ge4$ be an integer, let $X_1,X_2,\dots$ be independent and uniform on $\{2,\dots,M\}$, and put $L_k:=\lcm(X_1,\dots,X_k)$. We study
\begin{equation}\label{eq:Y}
Y_k:=\frac{\varphi(L_k)}{L_k}=\prod_{p\mid L_k}\Bigl(1-\frac1p\Bigr),
\end{equation}
the density of the integers coprime to $L_k$. It depends only on which primes $p\le M$ divide at least one draw. Write $P_M:=\prod_{p\le M}(1-1/p)$. Then $P_M\le Y_k\le1$, and $Y_k=P_M$ as soon as every prime up to $M$ has appeared. The value $1$, which never affects a least common multiple, is left out of the sampling range, so that every draw has a prime factor.

Least common multiples of random integers have been studied in several regimes. For a fixed number $k\ge2$ of draws, Hilberdink and T\'oth~\cite[Thm.~2.1]{HT} computed the mean of $f(L_k)$ for a class of multiplicative functions $f$ that contains $\varphi(n)/n$, Fern\'andez and Fern\'andez~\cite{FF} studied the distribution of the least common multiple, and Bostan, Marynych and Raschel~\cite[Thm.~2.3]{BMR} found the limit laws of $f(L_k)$ for multiplicative $f$. For a random subset of $\{1,\dots,n\}$ that keeps each integer with a given probability, Cilleruelo, Ru\'e, \v{S}arka and Zumalac\'arregui~\cite{CRSZ} determined the typical size of $\log\lcm$, and Alsmeyer, Kabluchko and Marynych~\cite{AKM} and Wang, Yang and Zhou~\cite{WYZ} proved limit theorems for it. Buraczewski, Iksanov and Marynych~\cite{BIM} proved a central limit theorem for $\log\lcm$ of $m$ uniform draws from $\{1,\dots,n\}$, with or without replacement, when $m\to\infty$ and $m=o(n)$. The regime where $m$ is of order $n$, which is our main concern, lies outside that range. The quantity $Y_k$ behaves differently from $\log L_k$. Primes much smaller than $k$ divide $L_k$ with probability close to $1$, and the randomness that remains comes from primes of order $k$, each of which is missing with probability bounded away from $0$ and $1$.

\subsection{Results}

Throughout, $\log$ is the natural logarithm and $p$ denotes a prime. For $p\le M$ put
\[
m_p:=\lfloor M/p\rfloor,\qquad \pi_p:=\frac{m_p}{M-1},\qquad q_p:=1-\pi_p,\qquad a_p:=\log(1-1/p)<0 .
\]
Thus $\pi_p=\PP(p\mid X_1)$. We begin with a fixed range and a growing number of draws.

\begin{theorem}[Fixed range]\label{thm:fixed}
Let $M\ge4$ and
\[
\alpha_M:=\sum_{M/2<p\le M}\frac1{p-1},\qquad
\beta_M:=\sum_{M/3<p\le M/2}\frac1{p-1}+\sum_{M/2<p<p'\le M}\frac1{(p-1)(p'-1)} .
\]
Then $\alpha_M>0$, and as $k\to\infty$ with $M$ fixed,
\[
\frac{\EE Y_k}{P_M}=1+\alpha_M\Bigl(1-\frac1{M-1}\Bigr)^k+\beta_M\Bigl(1-\frac2{M-1}\Bigr)^k+O_M\Bigl(\Bigl(1-\frac3{M-1}\Bigr)^k\Bigr).
\]
\end{theorem}

The main regime is $k=\lfloor cM\rfloor$ with $c>0$ fixed and $M\to\infty$. Then a prime $p$ with $m_p=j$ is missing from $L_k$ with probability close to $e^{-cj}$. Define
\[
A(c):=\sum_{j\ge1}e^{-cj}\log\Bigl(1+\frac1j\Bigr),\qquad
A_1(c):=\frac12\sum_{j\ge1}e^{-cj}\bigl(\log^2(j+1)-\log^2j\bigr).
\]

\begin{theorem}[Mean]\label{thm:mean}
Fix $c>0$ and let $k=\lfloor cM\rfloor$. As $M\to\infty$,
\[
\frac{\EE Y_k}{P_M}=1+\frac{A(c)}{\log M}+\frac{A_1(c)+\frac12A(c)^2}{(\log M)^2}+O_c\Bigl(\frac1{(\log M)^3}\Bigr).
\]
\end{theorem}

For the fluctuations we work with
\[
W_k:=\log Y_k-\mu_k,\qquad \mu_k:=\EE\log Y_k,\qquad s_k^2:=\Var W_k .
\]

\begin{theorem}[Variance]\label{thm:variance}
Fix $c>0$ and let $k=\lfloor cM\rfloor$. As $M\to\infty$,
\begin{equation}\label{eq:variance}
M\log M\cdot s_k^2=B(c)+\frac{B_1(c)}{\log M}+O_c\Bigl(\frac1{(\log M)^2}\Bigr),\qquad B(c):=\frac1{2\sinh c},
\end{equation}
where
\[
B_1(c):=\sum_{j\ge1}e^{-cj}\bigl(1-e^{-cj}\bigr)\int_j^{j+1}\log u\,du\;-\;c\,\Bigl(\sum_{j\ge1}j\,e^{-cj}\log\Bigl(1+\frac1j\Bigr)\Bigr)^2 .
\]
Moreover $B_1(c)>0$ for every $c>0$.
\end{theorem}

For a real random variable $Z$ and a function $G$ let $d(Z,G):=\sup_x|\PP(Z\le x)-G(x)|$. Let $\Phi$ and $\phi$ be the standard normal distribution function and density, and write $\dK(Z):=d(Z,\Phi)$ for the Kolmogorov distance to the standard normal law $\NN(0,1)$. Put $y:=e^{-c}$ and
\begin{equation}\label{eq:K3}
\begin{aligned}
K_3(c)&:=\sum_{j\ge1}\bigl(j+\tfrac12\bigr)e^{-cj}(1-e^{-cj})(1-2e^{-cj})\\
&\phantom{:}=\frac{y\,(y^6+2y^5+8y^4+10y^3+8y^2+2y+3)}{2(1-y^2)^2(1+y+y^2)^2}>0 .
\end{aligned}
\end{equation}

\begin{theorem}[Distance to normality]\label{thm:distance}
Fix $c>0$, let $k=\lfloor cM\rfloor$, and put
\[
\gamma_M:=\frac{K_3(c)}{B(c)^{3/2}}\sqrt{\frac{\log M}M} .
\]
As $M\to\infty$ the following hold.
\begin{enumerate}
\item $\displaystyle\sup_{x\in\RR}\Bigl|\PP\bigl(W_k/s_k\le x\bigr)-\Phi(x)-\frac{\gamma_M}6(1-x^2)\phi(x)\Bigr|=O_c\bigl(M^{-1/2}\bigr).$
\item $\displaystyle\dK(W_k/s_k)=\frac{K_3(c)}{6\sqrt{2\pi}\,B(c)^{3/2}}\sqrt{\frac{\log M}M}\,\Bigl(1+O_c\bigl((\log M)^{-1/2}\bigr)\Bigr).$ Parts \textup{(a)} and \textup{(b)} also hold with $W_k/s_k$ replaced by $(Y_k-\EE Y_k)/(e^{\mu_k}s_k)$ or by $(Y_k-\EE Y_k)/(\Var Y_k)^{1/2}$.
\item If the exact standard deviation is replaced by its limit, the distance is of order $1/\log M$:
\begin{align*}
\dK\Bigl(\sqrt{\tfrac{M\log M}{B(c)}}\;W_k\Bigr)&=\frac{B_1(c)}{2B(c)}\cdot\frac1{\sqrt{2\pi e}\,\log M}+O_c\bigl((\log M)^{-2}\bigr),\\
\dK\Bigl(\sqrt{\tfrac{M\log M}{B(c)}}\;\frac{Y_k-\EE Y_k}{P_M}\Bigr)&=\Bigl(A(c)+\frac{B_1(c)}{2B(c)}\Bigr)\frac1{\sqrt{2\pi e}\,\log M}+O_c\bigl((\log M)^{-2}\bigr).
\end{align*}
\end{enumerate}
\end{theorem}

The variance in Theorem~\ref{thm:variance} is carried by the roughly $M/\log M$ primes of order $M$, and $\sqrt{\log M/M}$ is the rate one expects from a sum of that many comparable independent terms. Part (c) says that normalizing by the limiting variance or by $P_M$ costs far more than the failure of normality itself.

The last theorem leaves the linear regime.

\begin{theorem}[Every growing sample size]\label{thm:general}
Fix $b\ge1$. Let $M\to\infty$ and $k=k(M)\le bM$.
\begin{enumerate}
\item If $k\to\infty$, then $s_k^2\asymp_b1/(k\log k)$ and
\[
\dK(W_k/s_k)=O_b\bigl((\log k/k)^{1/5}\bigr).
\]
In particular $W_k/s_k$ converges in law to $\NN(0,1)$. If also $k=o(M)$, then $s_k^2\sim1/(2k\log k)$.
\item Let $\kappa:=k/M$. Uniformly for $\sqrt M(\log M)^2\le k\le bM$,
\[
s_k^2=\frac{B(\kappa)}{M\log k}\Bigl(1+O_b\Bigl(\frac1{\log k}\Bigr)\Bigr),\quad
\dK(W_k/s_k)=\frac{K_3(\kappa)}{6\sqrt{2\pi}\,B(\kappa)^{3/2}}\sqrt{\frac{\log k}M}\,\Bigl(1+O_b\Bigl(\frac1{\sqrt{\log k}}\Bigr)\Bigr).
\]
If also $k=o(M)$, then $\dK(W_k/s_k)\sim\frac{17}{108\sqrt\pi}\sqrt{\log k/k}$.
\item If $k\ge1$ is fixed, then $W_k/s_k$ converges in law to a random variable that is bounded above. In particular the limit is not normal.
\end{enumerate}
\end{theorem}

Part (c) is included for contrast. The convergence in law of $Y_k$ for fixed $k$ also follows from~\cite[Thm.~2.3]{BMR}, since leaving out the value $1$ changes the law of the sample by at most $k/M$ in total variation. We give a short direct proof.

\subsection{Method and related work}

Two distinct primes larger than $\sqrt M$ have a product larger than $M$, so no draw is divisible by both. The multiples of the large primes therefore form disjoint cells, which together with one cell for the remaining integers partition the sampling range. Each draw falls into one cell, and a large prime is missing from $L_k$ exactly when its cell is empty. Up to a negligible error, $W_k$ is a weighted count of empty urns in a multinomial scheme. The number theory enters through the cell probabilities $m_p/(M-1)$ and the weights $\log(1-1/p)$, which are evaluated by the prime number theorem, and through a condition at high frequencies, which requires that the numbers $s\log(1-1/p)$ do not cluster near multiples of $2\pi$.

Berry--Esseen bounds for the number of empty urns go back to Englund~\cite{Englund} for equal cell probabilities and to Quine and Robinson~\cite{QR} for unequal ones, and Hwang and Janson~\cite{HJ} proved local limit theorems. Edgeworth expansions for sums of functions of the cell frequencies are treated by Mirakhmedov, Jammalamadaka and Mohamed~\cite{MJM}. Their general bound~\cite[Thm.~3.3]{MJM} does not give our result directly. For independent Poisson variables $\xi_j$ whose means $\lambda_j$ are the expected cell counts, it contains the term $k^{-2}\sum_j\EE(\xi_j-\lambda_j)^4$. The cell of the remaining integers has mean $\lambda_0\ge k/4$ and contributes at least $3\lambda_0^2/k^2\ge\frac3{16}$, which does not tend to $0$. Splitting this cell would make the term small, but the bound also contains an integral of the characteristic function over high frequencies, and this has to be controlled by the distribution of primes. We therefore prove the bound that we need in Theorem~\ref{thm:edgeworth}, uniformly in $k$, and treat the high frequencies in Lemma~\ref{lem:high}.

For $k<\sqrt M$ the relevant primes no longer have disjoint sets of multiples. Theorem~\ref{thm:general}(a) is proved instead by the martingale inequality of Heyde and Brown~\cite{HB}, with a variance bound of Efron--Stein type that does not use disjointness.

\medskip
\noindent\textbf{Conventions.} $C$, $c_0,c_1,\dots$ denote positive absolute constants, and $C$ may change from line to line. $C_b,c_b$ may depend on $b$, and $C_c$ may depend on $c$. $M_0$ denotes a bound beyond which $M$ is taken to lie, possibly depending on the same parameters. Sums over $p,p'$ run over primes, at most $M$ when the draws are involved, and sums over $p\ne p'$ run over ordered pairs.

\section{Preliminaries}\label{sec:prelim}

\subsection{Avoidance probabilities}

For a set $T$ of primes $p\le M$ let $q_T$ be the probability that no prime of $T$ divides $X_1$, so $q_\varnothing=1$ and $q_{\{p\}}=q_p$, and write $q_{pp'}:=q_{\{p,p'\}}$. By independence
\begin{equation}\label{eq:avoid}
\PP(\text{no prime of }T\text{ divides }L_k)=q_T^k,\qquad q_T\le\min_{p\in T}q_p\quad(T\ne\varnothing).
\end{equation}

\begin{lemma}\label{lem:disjoint}
\begin{enumerate}
\item If all primes of $T$ exceed $\sqrt M$, then $q_T=1-\sum_{p\in T}\pi_p\le\prod_{p\in T}q_p$.
\item If $p\le\sqrt M$, then $q_p^k\le e^{-k/(\sqrt M+1)}$. In particular $q_p^k\le e^{-(\log M)^2/2}$ if $k\ge\sqrt M(\log M)^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Two distinct primes of $T$ have product larger than $M$, so the events $\{p\mid X_1\}$, $p\in T$, are disjoint. The inequality is $1-\sum\pi_p\le\prod(1-\pi_p)$.
(b) Here $m_p\ge\lfloor\sqrt M\rfloor\ge\sqrt M-1$, so $q_p^k\le\exp(-k(\sqrt M-1)/(M-1))$. The last claim follows from $\sqrt M/(\sqrt M+1)\ge\frac12$.
\end{proof}

Since $\log Y_k=\sum_{p\le M}a_p\one\{p\mid L_k\}$, \eqref{eq:avoid} gives $\mu_k=\sum_{p\le M}a_p(1-q_p^k)$ and
\begin{equation}\label{eq:var-exact}
s_k^2=\sum_{p\le M}a_p^2q_p^k(1-q_p^k)+\sum_{p\ne p'}a_pa_{p'}\bigl(q_{pp'}^k-(q_pq_{p'})^k\bigr).
\end{equation}

\subsection{Prime sums over levels}

Let $\PL:=\{p:\sqrt M<p\le M\}$. We use the prime number theorem in the form
\begin{equation}\label{eq:pnt}
\pi(t)=\li(t)+O\bigl(t\,e^{-c_0\sqrt{\log t}}\bigr)\qquad(t\ge2),
\end{equation}
see~\cite[Ch.~II.4]{Tenenbaum}.

\begin{lemma}[Level sums]\label{lem:levels}
Let $J:=\lfloor\sqrt M\rfloor-1$. There is $c_1>0$ such that for $r\in\{1,2,3,4\}$, $M\ge M_0$ and every $g:\{1,2,\dots\}\to\RR$,
\[
\sum_{p\in\PL}\frac{g(m_p)}{p^r}=M^{1-r}\sum_{j=1}^{J}g(j)\int_j^{j+1}\frac{u^{r-2}\,du}{\log(M/u)}+E_g ,
\]
where
\[
|E_g|\le CM^{1-r}e^{-c_1\sqrt{\log M}}\Bigl(|g(1)|+J^{r-1}|g(J)|+\sum_{j=2}^{J}j^{r-1}|g(j)-g(j-1)|\Bigr)+2M^{-r/2}|g(J+1)| .
\]
Moreover $\bigl||a_p|^r-p^{-r}\bigr|\le15\,p^{-r-1}$ for every prime $p$.
\end{lemma}

\begin{proof}
For $t\ge2$ put
\[
E_r(t):=(\pi(t)-\li(t))t^{-r}-r\int_t^\infty(\pi(u)-\li(u))u^{-r-1}\,du .
\]
By~\eqref{eq:pnt}, $|E_r(t)|\le Ct^{1-r}e^{-(c_0/2)\sqrt{\log t}}$, and integration by parts gives, for $2\le t_1<t_2$,
\[
\sum_{t_1<p\le t_2}p^{-r}=\int_{t_1}^{t_2}\frac{dt}{t^r\log t}+E_r(t_2)-E_r(t_1).
\]
For $j\le J$ the primes of $\PL$ with $m_p=j$ are the primes in $(M/(j+1),M/j]$, and $t=M/u$ turns the integral over this interval into $M^{1-r}\int_j^{j+1}u^{r-2}\,du/\log(M/u)$. The remaining primes of $\PL$ lie in $(\sqrt M,M/(J+1)]$, an interval of length at most $2$, and have $m_p=J+1$. There are at most two of them. Summation by parts in $j$ gives
\begin{multline*}
\sum_{j=1}^{J}g(j)\bigl(E_r(M/j)-E_r(M/(j+1))\bigr)\\
=g(1)E_r(M)-g(J)E_r\bigl(M/(J+1)\bigr)+\sum_{j=2}^{J}\bigl(g(j)-g(j-1)\bigr)E_r(M/j),
\end{multline*}
and $|E_r(M/j)|\le Cj^{r-1}M^{1-r}e^{-c_1\sqrt{\log M}}$ for $j\le J+1$, since $M/j\ge\sqrt M$. Finally $|a_p|=p^{-1}(1+\vartheta)$ with $0\le\vartheta\le1/p$, so $\bigl||a_p|^r-p^{-r}\bigr|\le p^{-r}((1+1/p)^r-1)\le15\,p^{-r-1}$.
\end{proof}

\begin{lemma}[Linear regime]\label{lem:linear}
Fix $c>0$ and let $k=\lfloor cM\rfloor$, $\lambda_p:=k\pi_p$. Let $f:[0,\infty)\to\RR$ satisfy $|f(x)|\le C_fe^{-x/2}$ and $|f(x)-f(x')|\le C_f|x-x'|e^{-\min(x,x')/2}$. For $r\in\{1,2,3,4\}$,
\[
\sum_{p\in\PL}\frac{f(\lambda_p)}{p^r}=\frac{M^{1-r}}{\log M}\sum_{j\ge1}f(cj)\int_j^{j+1}u^{r-2}\Bigl(1+\frac{\log u}{\log M}\Bigr)du+O\Bigl(\frac{M^{1-r}}{(\log M)^3}\Bigr),
\]
where the implied constant depends on $c$ and $C_f$. The same holds with $p^{-r}$ replaced by $|a_p|^r$ or by $(p-1)^{-r}$.
\end{lemma}

\begin{proof}
Put $\kappa':=k/(M-1)=c+O_c(1/M)$, so $\lambda_p=\kappa'm_p$, and apply Lemma~\ref{lem:levels} with $g(j):=f(\kappa'j)$. Since $|g(j)-g(j-1)|\le C_f\kappa'e^{-\kappa'(j-1)/2}$, the first part of $E_g$ is $O(M^{1-r}e^{-c_1\sqrt{\log M}})$, and $g(J+1)$ is exponentially small in $\sqrt M$. In the main term $|f(\kappa'j)-f(cj)|\le CjM^{-1}e^{-cj/3}$, so $f(\kappa'j)$ may be replaced by $f(cj)$. For $1\le u\le J+1\le\sqrt M$ we have $\log u\le\frac12\log M$ and
\[
\frac1{\log M-\log u}=\frac1{\log M}+\frac{\log u}{(\log M)^2}+O\Bigl(\frac{(\log u)^2}{(\log M)^3}\Bigr),
\]
and $\sum_je^{-cj/2}\int_j^{j+1}u^{r-2}(\log u)^2\,du<\infty$. Extending the sum to all $j$ costs an exponentially small amount. For the last claim, $|a_p|^r$ and $(p-1)^{-r}$ equal $p^{-r}(1+O(M^{-1/2}))$ on $\PL$, and the formula applied to $|f|$ gives $\sum_{\PL}|f(\lambda_p)|p^{-r}=O(M^{1-r}/\log M)$.
\end{proof}

\section{The mean}\label{sec:mean}

\begin{proposition}[Exact identity]\label{prop:identity}
For all $M\ge2$ and $k\ge1$,
\[
\EE Y_k=P_M\sum_T q_T^k\prod_{p\in T}\frac1{p-1},
\]
where $T$ runs over all sets of primes $p\le M$.
\end{proposition}

\begin{proof}
By~\eqref{eq:Y},
\[
\frac{Y_k}{P_M}=\prod_{p\le M}\Bigl(1-\frac1p\Bigr)^{-\one\{p\nmid L_k\}}=\prod_{p\le M}\Bigl(1+\frac{\one\{p\nmid L_k\}}{p-1}\Bigr).
\]
Expand the product over sets $T$, take expectations and use~\eqref{eq:avoid}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
Let $n_T$ be the number of $x\in\{2,\dots,M\}$ divisible by some prime of $T$, so $q_T=1-n_T/(M-1)$. The primes of $T$ are themselves such integers, so $n_T\ge|T|$. We have $n_T=1$ exactly when $T=\{p\}$ with $p>M/2$. We have $n_T=2$ exactly when either $T=\{p\}$ with $m_p=2$, that is $M/3<p\le M/2$, or $T=\{p,p'\}$ and no further multiple of $p$ or $p'$ is at most $M$. In the second case $2p$ and $2p'$ are composite, hence not in $T$, so both primes exceed $M/2$. All other nonempty $T$ have $n_T\ge3$, and there are finitely many of them. The formula follows from Proposition~\ref{prop:identity}, and $\alpha_M>0$ by Bertrand's postulate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mean}]
Let $S:=\sum_{p\in\PL}q_p^k/(p-1)$. Let $M$ be so large that $k\ge\sqrt M(\log M)^2$. In Proposition~\ref{prop:identity} the sets $T$ that contain a prime $p\le\sqrt M$ satisfy $q_T^k\le e^{-(\log M)^2/2}$ by~\eqref{eq:avoid} and Lemma~\ref{lem:disjoint}(b), so together they contribute at most
\[
e^{-(\log M)^2/2}\prod_{p\le M}\Bigl(1+\frac1{p-1}\Bigr)=\frac{e^{-(\log M)^2/2}}{P_M}
\]
to $\EE Y_k/P_M$, which is smaller than any power of $1/M$. For $T\subset\PL$ we have $q_T\le\prod_{p\in T}q_p$ by Lemma~\ref{lem:disjoint}(a). Hence the sets $T\subset\PL$ with $|T|\ge3$ contribute at most $\sum_{r\ge3}S^r/r!\le S^3$ when $S\le1$.

For a pair $p\ne p'$ in $\PL$ we have $q_{pp'}=q_pq_{p'}(1-\delta)$ with $\delta=\pi_p\pi_{p'}/(q_pq_{p'})\le2\pi_p\pi_{p'}$, so
\[
0\le(q_pq_{p'})^k-q_{pp'}^k\le2k\pi_p\pi_{p'}(q_pq_{p'})^k\le\frac2k,
\]
because $k\pi_pq_p^k\le k\pi_pe^{-k\pi_p}\le1$. Since $\sum_{\PL}1/(p-1)=\log2+o(1)$ by Mertens' theorem, the pairs contribute
\[
\sum_{\substack{p<p'\\p,p'\in\PL}}\frac{q_{pp'}^k}{(p-1)(p'-1)}=\frac12S^2-\frac12\sum_{p\in\PL}\frac{q_p^{2k}}{(p-1)^2}+O\Bigl(\frac1k\Bigr)=\frac12S^2+O_c\bigl(M^{-1/2}\bigr).
\]
Altogether $\EE Y_k/P_M=1+S+\frac12S^2+O(S^3)+O_c(M^{-1/2})$. For $\pi\le\frac12$ we have $0\le e^{-k\pi}-(1-\pi)^k\le k\pi^2e^{-k\pi}$, so $|q_p^k-e^{-\lambda_p}|\le\lambda_p^2e^{-\lambda_p}/k\le1/k$, and Lemma~\ref{lem:linear} with $r=1$ and $f(x)=e^{-x}$ gives
\[
S=\frac{A(c)}{\log M}+\frac{A_1(c)}{(\log M)^2}+O_c\Bigl(\frac1{(\log M)^3}\Bigr),
\]
since $\int_j^{j+1}u^{-1}du=\log(1+1/j)$ and $\int_j^{j+1}u^{-1}\log u\,du=\frac12(\log^2(j+1)-\log^2j)$. Inserting this proves the theorem.
\end{proof}

\section{Large primes as urns}\label{sec:urns}

This section bounds the distance between the law of $W_k/s_k$ and a first-order Edgeworth approximation in terms of a few prime sums. Throughout, $\sqrt M(\log M)^2\le k\le bM$ with $b\ge1$ fixed.

\subsection{The occupancy representation}

For $p\in\PL$ let $\mathcal C_p$ be the set of multiples of $p$ in $\{2,\dots,M\}$, and let $\mathcal C_0$ be the complement of their union. By Lemma~\ref{lem:disjoint}(a) the sets $\mathcal C_0$ and $\mathcal C_p$ ($p\in\PL$) partition $\{2,\dots,M\}$. Let $\nu_p:=\#\{i\le k:X_i\in\mathcal C_p\}$ and $\pi_0:=1-\sum_{p\in\PL}\pi_p$. Then $(\nu_0,(\nu_p)_{p\in\PL})$ is multinomial with $k$ trials and cell probabilities $(\pi_0,(\pi_p))$, and $\{p\mid L_k\}=\{\nu_p\ge1\}$ for $p\in\PL$. By Mertens' theorem $\sum_{\PL}\pi_p\le\frac M{M-1}\sum_{\PL}\frac1p=\log2+o(1)$, hence
\begin{equation}\label{eq:pi0}
\pi_0\ge\tfrac14\qquad(M\ge M_0).
\end{equation}
Put
\[
G_k:=\sum_{p\in\PL}a_p\bigl(\one\{\nu_p\ge1\}-1+q_p^k\bigr),\qquad \delta_k:=\sum_{p\le\sqrt M}q_p^k,\qquad \Lambda(M):=\sum_{p\le M}\frac1{p-1}.
\]
Then $\EE G_k=0$ and $\delta_k\le\sqrt M\,e^{-(\log M)^2/2}$ by Lemma~\ref{lem:disjoint}(b).

\begin{lemma}[Reduction to large primes]\label{lem:reduction}
There is a constant $\eta_k$, not random, with $|\eta_k|\le\delta_k$ and $\PP(W_k\ne G_k+\eta_k)\le\delta_k$. Moreover $|s_k^2-\Var G_k|\le5\Lambda(M)^2\delta_k^{1/2}$.
\end{lemma}

\begin{proof}
Let $\mathcal E$ be the event that every prime $p\le\sqrt M$ divides $L_k$, so $\PP(\mathcal E^c)\le\delta_k$. The difference $H:=W_k-G_k=\sum_{p\le\sqrt M}a_p(\one\{p\mid L_k\}-1+q_p^k)$ equals $\eta_k:=\sum_{p\le\sqrt M}a_pq_p^k$ on $\mathcal E$. Everywhere $|H|\le\Lambda(M)$ and $|G_k|\le\Lambda(M)$, so $\EE H^2\le\eta_k^2+\Lambda(M)^2\delta_k\le2\Lambda(M)^2\delta_k$. The second claim follows from $|\Var(G_k+H)-\Var G_k|\le2(\Var G_k)^{1/2}(\EE H^2)^{1/2}+\EE H^2$.
\end{proof}

\subsection{Poissonization}

Let $\xi_0$ and $\xi_p$ ($p\in\PL$) be independent Poisson variables with means $\lambda_0:=k\pi_0$ and $\lambda_p:=k\pi_p$, and let $N:=\xi_0+\sum_{\PL}\xi_p$, which is Poisson with mean $k$. Conditionally on $N=k$ the vector $(\xi_0,(\xi_p))$ has the law of $(\nu_0,(\nu_p))$. Put
\[
S_1:=\sum_{p\in\PL}a_p\bigl(\one\{\xi_p\ge1\}-1+e^{-\lambda_p}\bigr),\qquad \theta_k:=\sum_{p\in\PL}a_p\bigl(q_p^k-e^{-\lambda_p}\bigr).
\]
Then the law of $G_k$ is the conditional law of $S_1+\theta_k$ given $N=k$. For real $s,t$ let $\psi(s,t):=\EE\exp\{isS_1+it(N-k)\}$. Since $N-k$ is an integer,
\begin{equation}\label{eq:inversion}
\EE\bigl[e^{isS_1};N=k\bigr]=\frac1{2\pi}\int_{-\pi}^{\pi}\psi(s,t)\,dt,\qquad \PP(N=k)=\frac{e^{-k}k^k}{k!}\ge\frac1{e\sqrt k}.
\end{equation}
For $\lambda\ge0$ and complex $\sigma,t$ with $|e^{-\lambda e^{it}}(e^{-i\sigma}-1)|<1$ define
\[
h_\lambda(\sigma,t):=i\sigma e^{-\lambda}+\Log\bigl(1+e^{-\lambda e^{it}}(e^{-i\sigma}-1)\bigr),
\]
with the principal branch.

\begin{lemma}[One urn]\label{lem:urn}
Let $\xi$ be Poisson with mean $\lambda$. For real $\sigma,t$,
\[
\EE\exp\bigl\{i\sigma(\one\{\xi\ge1\}-1+e^{-\lambda})+it(\xi-\lambda)\bigr\}=e^{\lambda(e^{it}-1-it)}\,e^{i\sigma e^{-\lambda}}\bigl(1+e^{-\lambda e^{it}}(e^{-i\sigma}-1)\bigr).
\]
Hence, whenever every $h_{\lambda_p}(sa_p,t)$ is defined,
\begin{equation}\label{eq:psi}
\psi(s,t)=\exp\Bigl\{k(e^{it}-1-it)+\sum_{p\in\PL}h_{\lambda_p}(sa_p,t)\Bigr\}.
\end{equation}
\end{lemma}

\begin{proof}
Splitting off the event $\xi=0$, the expectation equals $e^{i\sigma e^{-\lambda}}\bigl[\EE e^{it(\xi-\lambda)}+e^{-\lambda}e^{-it\lambda}(e^{-i\sigma}-1)\bigr]$, and $\EE e^{it(\xi-\lambda)}=e^{\lambda(e^{it}-1-it)}$. Factor this out. The variable $\xi_0$ contributes $e^{\lambda_0(e^{it}-1-it)}$, and $\lambda_0+\sum_{\PL}\lambda_p=k$.
\end{proof}

\subsection{Taylor estimates for one urn}

Let $v(\lambda):=e^{-\lambda}(1-e^{-\lambda})$ and $w(\lambda):=e^{-\lambda}(1-e^{-\lambda})(2e^{-\lambda}-1)$ be the variance and the third cumulant of $\one\{\xi\ge1\}$, and let $\omega(\lambda):=\min(1,\lambda)e^{-\lambda/2}$.

\begin{lemma}\label{lem:taylor}
There is an absolute constant $C_*$ such that the following holds for $\lambda\ge0$ and real $\sigma,t$ with $|t|\le\frac18$ and either $|\sigma|\le\frac1{16}$ or $\lambda\ge2$. The number $h_\lambda(\sigma,t)$ is defined, and
\begin{enumerate}
\item $\bigl|h_\lambda(\sigma,t)+\frac12v(\lambda)\sigma^2+\lambda e^{-\lambda}\sigma t\bigr|\le C_*\,\omega(\lambda)\bigl(|\sigma|^3+|\sigma|t^2\bigr)$;
\item there are $e_1(\lambda),e_2(\lambda)\in\CC$ with $|e_1|,|e_2|\le C_*\,\omega(\lambda)$ and
\[
\Bigl|h_\lambda(\sigma,t)+\tfrac12v(\lambda)\sigma^2+\lambda e^{-\lambda}\sigma t+\tfrac i6w(\lambda)\sigma^3-e_1\sigma^2t-e_2\sigma t^2\Bigr|\le C_*\,\omega(\lambda)\bigl(\sigma^4+|\sigma||t|^3\bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{A bound on a polydisc.} Let $D:=\{(\sigma,t)\in\CC^2:|\sigma|\le\frac14,\ |t|\le\frac12\}$. On $D$ we have $\operatorname{Re}e^{it}\ge e^{-1/2}\cos\frac12>0.53$ and $|e^{-i\sigma}-1|\le|\sigma|e^{|\sigma|}<0.33$. So $z:=e^{-\lambda e^{it}}(e^{-i\sigma}-1)$ satisfies $|z|\le0.33\,e^{-0.53\lambda}$, the function $h_\lambda$ is holomorphic on $D$, and $|h_\lambda|\le\frac14e^{-\lambda}+|z|/(1-|z|)\le e^{-\lambda/2}$. If $\lambda\le\frac18$, write $e^{-\lambda e^{it}}=1+\zeta$ with $|\zeta|\le\lambda|e^{it}|e^{\lambda|e^{it}|}\le2.1\lambda$. Then $1+z=e^{-i\sigma}(1+\zeta(1-e^{i\sigma}))$ with $|\zeta(1-e^{i\sigma})|\le0.7\lambda<0.1$, and by continuity from $\sigma=0$,
\[
h_\lambda(\sigma,t)=i\sigma(e^{-\lambda}-1)+\Log\bigl(1+\zeta(1-e^{i\sigma})\bigr),\qquad |h_\lambda|\le\tfrac14\lambda+0.8\lambda\le1.1\lambda .
\]
The two bounds together give $\sup_D|h_\lambda|\le8\,\omega(\lambda)$.

\emph{Taylor coefficients.} Since $h_\lambda(0,t)=0$, on $D$ we have $h_\lambda(\sigma,t)=\sum_{m\ge1,n\ge0}c_{mn}\sigma^mt^n$, and Cauchy's estimates give $|c_{mn}|\le8\,\omega(\lambda)4^m2^n$. The function $h_\lambda(\sigma,0)$ is the cumulant generating function $\log\EE e^{i\sigma(\beta-\EE\beta)}$ of $\beta:=\one\{\xi\ge1\}$, so $c_{10}=0$, $c_{20}=-\frac12v(\lambda)$ and $c_{30}=-\frac i6w(\lambda)$, and differentiation gives $c_{11}=-\lambda e^{-\lambda}$. For real $|\sigma|\le\frac1{16}$ and $|t|\le\frac18$ put $a:=4|\sigma|$ and $a':=2|t|$, so $a+a'\le\frac12$. For $n_0\ge3$,
\[
\sum_{\substack{m\ge1,\,n\ge0\\m+n\ge n_0}}|c_{mn}||\sigma|^m|t|^n\le8\,\omega(\lambda)\sum_{d\ge n_0}a(a+a')^{d-1}\le16\,\omega(\lambda)\,a(a+a')^{n_0-1}.
\]
Taking $n_0=3$ gives (a), and $n_0=4$ gives (b) with $e_1:=c_{21}$ and $e_2:=c_{12}$.

\emph{Large $\sigma$.} Let $\lambda\ge2$, let $|\sigma|>\frac1{16}$ be real and $|t|\le\frac18$. Then $|z|\le2e^{-\lambda\cos(1/8)}<0.28$, so $h_\lambda$ is defined and $|h_\lambda|\le|\sigma|e^{-\lambda}+1.4|z|\le Ce^{-\lambda/2}(1+|\sigma|)$. The polynomial terms in (a) and (b) are at most $C\omega(\lambda)(|\sigma|+\sigma^2+|\sigma|^3)$. For $|\sigma|>\frac1{16}$ all of this is at most $C\,\omega(\lambda)\min(|\sigma|^3,\sigma^4)$, since $\omega(\lambda)=e^{-\lambda/2}$.
\end{proof}

\subsection{An Edgeworth bound}

Define
\[
\sigma_1^2:=\sum_{p\in\PL}a_p^2v(\lambda_p),\qquad \varrho:=\sum_{p\in\PL}a_p\lambda_pe^{-\lambda_p},\qquad \sigma_c^2:=\sigma_1^2-\varrho^2/k,\qquad \kappa_3:=\sum_{p\in\PL}a_p^3w(\lambda_p),
\]
\[
\Gamma_m:=\sum_{p\in\PL}|a_p|^m\omega(\lambda_p)\quad(1\le m\le4),\qquad \gamma:=\frac{\kappa_3}{\sigma_c^3},
\]
\[
\eps_1:=\frac{\Gamma_1}{\sigma_ck},\quad \eps_2:=\frac{\Gamma_2}{\sigma_c^2\sqrt k},\quad \eps_3:=\frac{\Gamma_3}{\sigma_c^3},\quad \eps_4:=\frac{\Gamma_4}{\sigma_c^4},\quad \tau:=\frac{\max\{|a_p|:p\in\PL,\ \lambda_p<2\}}{\sigma_c},
\]
with $\tau:=0$ and $1/(16\tau):=+\infty$ if the set is empty, which happens when $k\ge2(M-1)$. Here $\sigma_1^2=\Var S_1$, $\varrho=\Cov(S_1,N)$, $\kappa_3$ is the third cumulant of $S_1$, and $\sigma_c^2$ is the variance that remains after regressing $S_1$ on $N$. Let
\[
G_\gamma(x):=\Phi(x)+\frac\gamma6(1-x^2)\phi(x),\qquad \widehat G_\gamma(x):=e^{-x^2/2}\Bigl(1+\frac\gamma6(ix)^3\Bigr).
\]
The second function is the Fourier--Stieltjes transform of the first.

\begin{lemma}\label{lem:params}
Let $M\ge M_0(b)$ and $\sqrt M(\log M)^2\le k\le bM$.
\begin{enumerate}
\item $\frac14\sigma_1^2\le\sigma_c^2\le\sigma_1^2\le\Gamma_2$, and $r:=\varrho/(\sigma_c\sqrt k)$ satisfies $|r|\le\sqrt3$.
\item $|\varrho|\le\Gamma_1$, $|\theta_k|\le3\Gamma_1/k$ and $|\gamma|\le\eps_3$.
\item $\eps_2\ge k^{-1/2}$.
\item $|\Var G_k-\sigma_c^2|\le C(\Gamma_2/k+\Gamma_1^2/k^2)$, so $|\Var G_k/\sigma_c^2-1|\le C(\eps_2k^{-1/2}+\eps_1^2)$.
\item $M^{-3}\le\sigma_c\le1$ and $\eps_3\ge M^{-1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $\xi_0$ is independent of $S_1$, Cauchy--Schwarz and~\eqref{eq:pi0} give $\varrho^2=\Cov(S_1,N-\xi_0)^2\le\sigma_1^2(k-\lambda_0)\le\frac34\sigma_1^2k$. Hence $\sigma_c^2\ge\frac14\sigma_1^2$ and $r^2\le\frac34\sigma_1^2/\sigma_c^2\le3$. Also $v\le\omega$.

(b) We have $\lambda e^{-\lambda}\le\omega(\lambda)$, $\lambda^2e^{-\lambda}\le3\,\omega(\lambda)$ and $|w|\le v\le\omega$, since $|2e^{-\lambda}-1|\le1$. As in the proof of Theorem~\ref{thm:mean}, $|q_p^k-e^{-\lambda_p}|\le\lambda_p^2e^{-\lambda_p}/k$.

(c) This is $\Gamma_2\ge\sigma_c^2$.

(d) For $p\ne p'$ in $\PL$ we have $q_{pp'}=1-\pi_p-\pi_{p'}$. Compare
\[
\Var G_k=\sum_pa_p^2q_p^k(1-q_p^k)+\sum_{p\ne p'}a_pa_{p'}\bigl(q_{pp'}^k-(q_pq_{p'})^k\bigr)
\]
with $\sigma_c^2=\sum_pa_p^2v(\lambda_p)-k^{-1}\bigl(\sum_pa_p\lambda_pe^{-\lambda_p}\bigr)^2$. The diagonal terms differ by at most $2a_p^2\lambda_p^2e^{-\lambda_p}/k$ each. For a pair write $u:=\pi_p$, $u':=\pi_{p'}$, $E:=e^{-k(u+u')}$, $Q:=(q_pq_{p'})^k$ and $\delta:=uu'/((1-u)(1-u'))$. Then $q_{pp'}^k=Q(1-\delta)^k$ and
\[
q_{pp'}^k-Q+kuu'E=-(Q-E)\bigl(1-(1-\delta)^k\bigr)-E\bigl(1-(1-\delta)^k-k\delta\bigr)-Ek(\delta-uu').
\]
We have $|Q-E|\le k(u^2+u'^2)E$, $0\le1-(1-\delta)^k\le k\delta$, $|1-(1-\delta)^k-k\delta|\le(k\delta)^2$ and $|\delta-uu'|\le Cuu'(u+u')$. Each term on the right is therefore at most $k^{-2}$ times a polynomial in $\lambda_p,\lambda_{p'}$, divisible by $\lambda_p\lambda_{p'}$, times $e^{-\lambda_p-\lambda_{p'}}$. So the left side is at most $C\omega(\lambda_p)\omega(\lambda_{p'})/k^2$, and summing gives (d).

(e) The primes in $(M/2,M]$ have $\lambda_p=k/(M-1)\in[M^{-1/2},2b]$, so $v(\lambda_p)\ge c_bM^{-1/2}$. There are at least $M/(3\log M)$ of them, and $a_p^2\ge M^{-2}$, so $\sigma_1^2\ge4M^{-6}$. Also $\sigma_1^2\le\sum_{\PL}a_p^2\le1$. Finally $\Gamma_3\ge M^{-1}\Gamma_2\ge M^{-1}\sigma_c^2$, so $\eps_3\ge M^{-1}/\sigma_c\ge M^{-1}$.
\end{proof}

\begin{theorem}[Edgeworth bound]\label{thm:edgeworth}
For every $b\ge1$ there are constants $C_b$, $c_b>0$ and $M_0(b)$ with the following property. Let $M\ge M_0(b)$ and $\sqrt M(\log M)^2\le k\le bM$. Put $X:=\min\{c_b/\eps_3,\,1/(16\tau)\}$ and assume $\eps_1(\log M)^2\le c_b$ and $X\ge1$. Let $\chi_k(x):=\EE[e^{ixS_1/\sigma_c}\mid N=k]$. Then for every $T\ge X$,
\[
d\bigl(W_k/s_k,G_\gamma\bigr)\le C_b\bigl(\eps_1+\eps_2+\eps_3^2+\eps_4\bigr)+\frac{C_b}T+\frac1\pi\int_{X\le|x|\le T}\frac{|\chi_k(x)|}{|x|}\,dx+C_be^{-X^2/8}+\frac1M .
\]
\end{theorem}

\begin{proof}
Write $s:=x/\sigma_c$, $y:=t\sqrt k$, $t_1:=(\log M)/\sqrt k\le\frac18$ and $I(s):=\EE[e^{isS_1};N=k]$. In Steps 1 to 3 let $|x|\le X$.

\emph{Step 1: $|t|\le t_1$.} If $\lambda_p<2$ then $|sa_p|\le X\tau\le\frac1{16}$, so Lemma~\ref{lem:taylor} applies to every term in~\eqref{eq:psi}. Put $\Theta_0(t):=k(e^{it}-1-it+t^2/2)$. Summing part (a) and using $s^2\sigma_1^2+2st\varrho+kt^2=x^2+(y+rx)^2$, we get
\[
\psi(s,t)=\exp\bigl\{-\tfrac12\bigl(x^2+(y+rx)^2\bigr)+\Theta_0(t)+\Theta_1(s,t)\bigr\},\qquad |\Theta_1|\le C_*\bigl(\eps_3|x|^3+\eps_1|x|y^2\bigr).
\]
Moreover $|\Theta_0|\le|y|^3/(6\sqrt k)\le\frac1{16}$, and by part (b)
\[
\Theta_1=\tfrac\gamma6(ix)^3+\Theta_2+\Theta_3,\quad |\Theta_2|\le C_*\bigl(\eps_2x^2|y|+\eps_1|x|y^2\bigr),\quad |\Theta_3|\le C_*\Bigl(\eps_4x^4+\frac{\eps_1|x||y|^3}{\sqrt k}\Bigr).
\]
Since $\eps_3|x|\le c_b$ and $C_*\eps_1|x|y^2\le x^2/32+8C_*^2\eps_1^2(\log M)^4$, we have $|\Theta_1|\le x^2/16+\frac1{16}$ when $c_b$ is small. As $\psi(0,t)=e^{\Theta_0-y^2/2}$,
\begin{multline*}
\psi(s,t)-\widehat G_\gamma(x)\psi(0,t)=e^{\Theta_0-x^2/2}\Bigl\{e^{-(y+rx)^2/2}\bigl(e^{\Theta_1}-1-\tfrac\gamma6(ix)^3\bigr)\\
+\bigl(1+\tfrac\gamma6(ix)^3\bigr)\bigl(e^{-(y+rx)^2/2}-e^{-y^2/2}\bigr)\Bigr\}.
\end{multline*}
In the first term $|e^{\Theta_1}-1-\frac\gamma6(ix)^3|\le|\Theta_2|+|\Theta_3|+\frac12|\Theta_1|^2e^{|\Theta_1|}$. Each summand has a factor $|x|$. We integrate in $t$ with $dt=dy/\sqrt k$ and use $\int_\RR|y|^je^{-(y+rx)^2/2}\,dy\le C_j(1+|x|)^j$, which holds because $|r|\le\sqrt3$. The term contributes at most
\[
Ck^{-1/2}\bigl(\eps_1+\eps_2+\eps_3^2+\eps_4\bigr)|x|(1+|x|)^7e^{-x^2/4}.
\]
In the second term write $e^{\Theta_0}=1+(e^{\Theta_0}-1)$. Since $\int_\RR(e^{-(y+rx)^2/2}-e^{-y^2/2})\,dy=0$, the part with $1$ equals minus the integral over $|y|>\log M$. Note that $|\gamma||x|\le\eps_3X\le c_b$, so the prefactor is at most $(1+x^2)e^{-x^2/2}$. If $|rx|\le\frac12\log M$, the mean value theorem applies, and otherwise $|x|\ge(\log M)/(2\sqrt3)$. In both cases this part is at most $Ck^{-1/2}|x|e^{-x^2/8}e^{-(\log M)^2/200}$. The part with $e^{\Theta_0}-1$, which is at most $|y|^3/(3\sqrt k)$ in modulus, contributes at most $Ck^{-1}|r||x|(1+|x|)^7e^{-x^2/4}$, and $|r|/\sqrt k=|\varrho|/(\sigma_ck)\le\eps_1$.

\emph{Step 2: $t_1<|t|\le\pi$.} Since $\xi_0$ is independent of the other variables and $\EE|S_1|\le\sigma_1\le2\sigma_c$,
\[
|\psi(s,t)-\psi(0,t)|\le2|x|e^{-\lambda_0(1-\cos t)},\qquad |\psi(0,t)|\le e^{-\lambda_0(1-\cos t)}.
\]
As $1-\cos t\ge2t^2/\pi^2$ and $\lambda_0\ge k/4$, the exponential is at most $e^{-(\log M)^2/(2\pi^2)}\le e^{-(\log M)^2/200}$. Also $|1-\widehat G_\gamma(x)|\le C|x|(1+|x|)^3$.

\emph{Step 3: characteristic functions.} By~\eqref{eq:inversion} and Steps 1 and 2,
\[
\Bigl|\frac{I(s)}{I(0)}-\widehat G_\gamma(x)\Bigr|\le C\bigl(\eps_1+\eps_2+\eps_3^2+\eps_4\bigr)|x|(1+|x|)^7e^{-x^2/8}+C\sqrt k\,|x|(1+|x|)^3e^{-(\log M)^2/200}.
\]
The characteristic function of $G_k/\sigma_c$ is $e^{ix\theta_k/\sigma_c}I(s)/I(0)$, and $|\theta_k|/\sigma_c\le3\eps_1$, so the same bound holds for it with a larger $C$.

\emph{Step 4: smoothing.} The variable $G_k/\sigma_c$ has mean $0$ and bounded range. Since $X\ge1$, we have $|\gamma|\le\eps_3\le c_b\le1$. So $G_\gamma'(x)=\phi(x)\bigl(1+\frac\gamma6(x^3-3x)\bigr)$ and $xG_\gamma'(x)$ are bounded by an absolute constant. Moreover $G_\gamma$ has limits $0$ and $1$ at $\mp\infty$, which it approaches at a Gaussian rate, and $\widehat G_\gamma'(0)=0$. Esseen's inequality~\cite[Ch.~XVI.3, Lemma~2]{Feller} gives
\[
d(G_k/\sigma_c,G_\gamma)\le\frac1\pi\int_{-T}^{T}\frac{|\EE e^{ixG_k/\sigma_c}-\widehat G_\gamma(x)|}{|x|}\,dx+\frac CT .
\]
On $|x|\le X$ use Step 3. Since $X\le c_bM$ by Lemma~\ref{lem:params}(e), the second term there integrates to at most $M^{-2}$. On $X<|x|\le T$ bound the numerator by $|\chi_k(x)|+|\widehat G_\gamma(x)|$, where $\int_{|x|>X}|\widehat G_\gamma(x)|\,dx/|x|\le Ce^{-X^2/8}$ because $|\gamma|\le c_b/X$.

\emph{Step 5: from $G_k$ to $W_k$.} By Lemma~\ref{lem:reduction}, $\PP(W_k\le xs_k)$ differs by at most $\delta_k$ from $\PP(G_k/\sigma_c\le ax-h)$ with $a:=s_k/\sigma_c$ and $h:=\eta_k/\sigma_c$. By Lemmas~\ref{lem:reduction} and~\ref{lem:params}(d),(e) and $|a-1|\le|a^2-1|$, we have $|a-1|\le C(\eps_2k^{-1/2}+\eps_1^2)+M^{-2}$ and $|h|\le M^{-2}$. If $|a-1|>\frac12$, then $\eps_1+\eps_2$ is bounded below and the theorem is trivial for large $C_b$. Otherwise the bounds on $G_\gamma'(x)$ and $xG_\gamma'(x)$ give $\sup_x|G_\gamma(ax-h)-G_\gamma(x)|\le C(|a-1|+|h|)$. Collecting the bounds proves the theorem.
\end{proof}

\section{Variance and distance to normality}\label{sec:proofs}

We evaluate the parameters of Theorem~\ref{thm:edgeworth} by the prime number theorem and control the high frequencies. As before, $b\ge1$ is fixed and $\sqrt M(\log M)^2\le k\le bM$. Put $\kappa:=k/M$ and $\kappa':=k/(M-1)$, so $\lambda_p=\kappa'm_p$.

\subsection{Size of the parameters}

The closed form in~\eqref{eq:K3} follows from $K_3(c)=R(y)-3R(y^2)+2R(y^3)$ with $R(z):=\sum_{j\ge1}(j+\frac12)z^j=\frac{z(3-z)}{2(1-z)^2}$. For $0<\kappa\le b+1$ we have $B(\kappa)\asymp_b\kappa^{-1}$ and $K_3(\kappa)\asymp_b\kappa^{-2}$. The second relation holds because $\kappa^2K_3(\kappa)$ is continuous and positive by~\eqref{eq:K3} and tends to
\begin{equation}\label{eq:1736}
\int_0^\infty xe^{-x}(1-e^{-x})(1-2e^{-x})\,dx=1-\tfrac34+\tfrac29=\tfrac{17}{36}\qquad(\kappa\to0).
\end{equation}
Termwise differentiation gives $|B'(\kappa)|\le C_b\kappa^{-2}$ and $|K_3'(\kappa)|\le C_b\kappa^{-3}$, so $B(\kappa')=B(\kappa)(1+O_b(1/M))$ and $K_3(\kappa')=K_3(\kappa)(1+O_b(1/M))$.

\begin{lemma}\label{lem:window}
For $M\ge M_0(b)$ and $\sqrt M(\log M)^2\le k\le bM$ the following hold, with $|\theta_i|\le C_b/\log k$ for $i\le3$.
\begin{enumerate}
\item $\displaystyle\sigma_c^2=\frac{B(\kappa)}{M\log k}(1+\theta_1)$ and $\displaystyle\kappa_3=\frac{K_3(\kappa)}{M^2\log k}(1+\theta_2)$.
\item $\Gamma_r\le C_bk^{1-r}/\log k$ for $1\le r\le4$, and $\sigma_c^2\asymp_b1/(k\log k)$.
\item $\eps_1\le C_b(k\log k)^{-1/2}$, $\eps_2\le C_bk^{-1/2}$, $\eps_3\le C_b\sqrt{\log k/k}$, $\eps_4\le C_b\log k/k$, $\tau\le C_b\sqrt{\log k/k}$, and
\[
\gamma=\frac{K_3(\kappa)}{B(\kappa)^{3/2}}\sqrt{\frac{\log k}M}\,(1+\theta_3).
\]
\item $s_k^2=\sigma_c^2(1+O_b(1/k))$.
\end{enumerate}
\end{lemma}

\begin{proof}
Each of $\sigma_1^2$, $\kappa_3$ and $\Gamma_r$ has the form $\sum_{\PL}f(\lambda_p)|a_p|^r$ with $f\in\{v,-w,\omega\}$, and each such $f$ satisfies $|f|\le\omega$ and $|f'(x)|\le2e^{-x/2}$ for $x\ne1$. Uniformly for $0<\kappa'\le b+1$ and $r\le4$ we have
\begin{align}
&\sum_{j\ge1}\omega(\kappa'j)\int_j^{j+1}u^{r-2}\bigl(1+|\log(\kappa u)|\bigr)\,du\le C_b\kappa^{1-r},\label{eq:F1}\\
&\sum_{j\ge2}j^{r-1}\bigl|f(\kappa'j)-f(\kappa'(j-1))\bigr|\le2\kappa'\sum_{j\ge2}j^{r-1}e^{-\kappa'(j-1)/2}\le C_b\kappa^{1-r}.\label{eq:F2}
\end{align}
For $r=1$ in~\eqref{eq:F1} use $\omega(x)\le x$ when $j\le1/\kappa'$. The other cases are Riemann-sum comparisons with $\int_0^\infty x^{r-2}\omega(x)(1+|\log x|)\,dx<\infty$. Since $\kappa'J\ge\frac12(\log M)^2$, the parts of these sums with $j>J$ are at most $e^{-(\log M)^2/8}$ for large $M$. We apply Lemma~\ref{lem:levels} with $g(j)=f(\kappa'j)$ and~\eqref{eq:F2}, first to the sums with $p^{-r}$, and then pass to $|a_p|^r=p^{-r}(1+O(M^{-1/2}))$ on $\PL$. This gives
\[
\sum_{p\in\PL}f(\lambda_p)|a_p|^r=M^{1-r}\sum_{j=1}^{J}f(\kappa'j)\int_j^{j+1}\frac{u^{r-2}\,du}{\log(M/u)}+O_b\bigl(k^{1-r}e^{-c_2\sqrt{\log M}}\bigr).
\]
For $1\le u\le\sqrt M$ we have $\log(M/u)=\log k-\log(\kappa u)\ge\frac12\log M\ge\frac13\log k$ for large $M$, so $|1/\log(M/u)-1/\log k|\le3|\log(\kappa u)|/(\log k)^2$. With~\eqref{eq:F1} the main term becomes
\[
\frac{M^{1-r}}{\log k}\sum_{j\ge1}f(\kappa'j)\int_j^{j+1}u^{r-2}\,du+O_b\Bigl(\frac{k^{1-r}}{(\log k)^2}\Bigr).
\]
For $f=v$, $r=2$ the sum is $\sum_je^{-\kappa'j}(1-e^{-\kappa'j})=(e^{\kappa'}-1)^{-1}-(e^{2\kappa'}-1)^{-1}=B(\kappa')$. For $f=-w$, $r=3$ it is $K_3(\kappa')$, and $\kappa_3=\sum_{\PL}(-w(\lambda_p))|a_p|^3$. This gives the formula for $\kappa_3$ and the one for $\sigma_1^2$ in place of $\sigma_c^2$. For $f=\omega$ it gives the bound on $\Gamma_r$. As $\varrho^2/k\le\Gamma_1^2/k\le C_b/(k(\log k)^2)$, the formula for $\sigma_1^2$ carries over to $\sigma_c^2$. This proves (a) and (b).

The bounds on $\eps_1,\dots,\eps_4$ in (c) follow from (b). If $\lambda_p<2$ then $m_p<2/\kappa'$, so $p>M/(m_p+1)\ge k/(b+3)$ and $|a_p|\le2(b+3)/k$, which bounds $\tau$. The formula for $\gamma$ follows from (a). For (d), Lemmas~\ref{lem:reduction} and~\ref{lem:params}(d) give $|s_k^2-\sigma_c^2|\le M^{-3}+C(\Gamma_2/k+\Gamma_1^2/k^2)\le C_b\sigma_c^2/k$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:variance}}

Let $k=\lfloor cM\rfloor$ and $\ell:=\log M$. By Lemma~\ref{lem:linear} with $r=2$ and $f=v$,
\[
\sigma_1^2=\frac1{M\ell}\Bigl(B(c)+\frac1\ell\sum_{j\ge1}v(cj)\int_j^{j+1}\log u\,du+O_c(\ell^{-2})\Bigr),
\]
and with $r=1$ and $f(x)=xe^{-x}$,
\[
\varrho=-\frac c\ell\sum_{j\ge1}je^{-cj}\log\Bigl(1+\frac1j\Bigr)+O_c(\ell^{-2}).
\]
Since $k=cM+O(1)$, the quantity $\sigma_c^2=\sigma_1^2-\varrho^2/k$ satisfies $M\ell\,\sigma_c^2=B(c)+B_1(c)/\ell+O_c(\ell^{-2})$, and~\eqref{eq:variance} follows from Lemma~\ref{lem:window}(d).

It remains to prove $B_1(c)>0$. Put $y:=e^{-c}\in(0,1)$, $\iota_j:=\int_j^{j+1}\log u\,du=(j+1)\log(j+1)-j\log j-1$ and $t_j:=j\log(1+1/j)\in(0,1)$, so that
\[
B_1(c)=\sum_{j\ge1}\iota_j(y^j-y^{2j})-c\Bigl(\sum_{j\ge1}t_jy^j\Bigr)^2 .
\]
The function $\frac12(1/y-y)+\log y$ has derivative $-(1-y)^2/(2y^2)\le0$ and vanishes at $y=1$, so $0<c=-\log y\le(1-y^2)/(2y)$. Hence $B_1(c)\ge(1-y)P(y)$ with
\[
P(y):=\frac1{1-y}\sum_{j\ge1}\iota_j(y^j-y^{2j})-\frac{1+y}{2y}\Bigl(\sum_{j\ge1}t_jy^j\Bigr)^2=\sum_{m\ge1}D_my^m .
\]
Using $(y^j-y^{2j})/(1-y)=\sum_{m=j}^{2j-1}y^m$ we find
\[
D_m=\sum_{j=\lceil(m+1)/2\rceil}^{m}\iota_j-\frac{T_m+T_{m-1}}2,\qquad T_m:=\sum_{i=1}^{m}t_it_{m+1-i},\quad T_0:=0 .
\]
We show $D_m>0$ for all $m$. Since $t_i<1$, the subtracted term is less than $m-\frac12$. Since $\iota_j\ge\log j$, for $m=2h$ the first sum is at least $h\log(h+1)$, which exceeds $2h-\frac12$ for $h\ge7$. For $m=2h+1$ it is at least $(h+1)\log(h+1)$, which exceeds $2h+\frac12$ for $h\ge6$. This covers $m\ge13$. The numbers $D_1,\dots,D_{12}$ are explicit combinations of logarithms of the integers up to $13$, and interval arithmetic with outward rounding gives the lower bounds
\begin{center}
\small\setlength{\tabcolsep}{4.2pt}
\begin{tabular}{lcccccccccccc}
\toprule
$m$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12\\
$D_m>$ & 0.146 & 0.107 & 0.669 & 0.505 & 1.408 & 1.197 & 2.356 & 2.121 & 3.486 & 3.236 & 4.772 & 4.512\\
\bottomrule
\end{tabular}
\end{center}
So $P(y)>0$ on $(0,1)$, and $B_1(c)>0$. \qed

\subsection{High frequencies}

Write $\|\theta\|:=\min_{n\in\mathbb Z}|\theta-2\pi n|$ for real $\theta$.

\begin{lemma}\label{lem:high}
Let $\eta\in(0,1]$ and $Q:=\frac12\min(k,M)$. There are $c(b,\eta)>0$ and $M_0(b,\eta)$ such that for $M\ge M_0(b,\eta)$ and all real $s$ with $\eta Q\le|s|\le Q^{3/2}$,
\[
\sup_{|t|\le\pi}|\psi(s,t)|\le\exp\bigl(-c(b,\eta)\,Q/\log Q\bigr).
\]
Consequently $|\chi_k(x)|\le e\sqrt k\,\exp(-c(b,\eta)Q/\log Q)$ whenever $\eta Q\le|x|/\sigma_c\le Q^{3/2}$.
\end{lemma}

\begin{proof}
\emph{One urn.} Let $\xi$ be Poisson with mean $\lambda\in[\frac12,\Lambda]$, where $\Lambda:=2b+3$, and put $\rho_n:=\PP(\xi=n)$ and $g:=\sum_{n\ge1}\rho_ne^{itn}$. Then $\EE\exp\{i\sigma\one\{\xi\ge1\}+it\xi\}=\rho_0+e^{i\sigma}g$, and
\[
1-|\rho_0+e^{i\sigma}g|^2=\bigl[(1-\rho_0)^2-|g|^2\bigr]+2\rho_0\sum_{n\ge1}\rho_n\bigl(1-\cos(\sigma+nt)\bigr).
\]
The bracket is nonnegative. Since $\sigma=2(\sigma+t)-(\sigma+2t)$, we have $\max(\|\sigma+t\|,\|\sigma+2t\|)\ge\|\sigma\|/3$, and $1-\cos\theta\ge2\|\theta\|^2/\pi^2$. With $\rho_0\ge e^{-\Lambda}$ and $\rho_1,\rho_2\ge\frac18e^{-\Lambda}$ this gives $1-|\rho_0+e^{i\sigma}g|^2\ge c_\Lambda\|\sigma\|^2$ with $c_\Lambda:=e^{-2\Lambda}/(18\pi^2)$, hence $|\rho_0+e^{i\sigma}g|\le\exp(-\frac12c_\Lambda\|\sigma\|^2)$ for all real $t$.

\emph{The primes in $(Q,2Q]$.} Since $Q\ge\sqrt M$, these primes lie in $\PL$. If $k\le M$, then $p\le k$ gives $m_p\ge\lfloor M/k\rfloor\ge M/(2k)$, and $p>k/2$ gives $m_p<2M/k$, so $\lambda_p\in[\frac12,3]$. If $k>M$, then $p>M/2$, $m_p=1$ and $\lambda_p\in(1,2b]$. So $\lambda_p\in[\frac12,\Lambda]$ in both cases. The modulus of $\psi(s,t)$ is a product of moduli of characteristic functions, so
\[
|\psi(s,t)|\le\exp\Bigl(-\frac{c_\Lambda}2\sum_{Q<p\le2Q}\|sa_p\|^2\Bigr).
\]

\emph{Counting.} Since $\|-sa_p\|=\|sa_p\|$, we may assume $s>0$. Let $\delta:=\eta/1000$. The function $\Psi(u):=-s\log(1-1/u)$ is decreasing on $[Q,2Q]$ with $|\Psi'(u)|=s/(u(u-1))\ge s/(4Q^2)$ and $\Psi(Q)-\Psi(2Q)\le2s/Q$, and $\|sa_p\|=\|\Psi(p)\|$. So the set of $u\in[Q,2Q]$ with $\|\Psi(u)\|<\delta$ is a union of at most $s/Q+2$ intervals, each of length at most $\ell_0:=8\delta Q^2/s$. As $s\le Q^{3/2}$, we have $\ell_0\ge8\delta Q^{1/2}\ge Q^{1/4}$ for large $Q$. By the inequality $\pi(x+u)-\pi(x)\le2u/\log u$ of Montgomery and Vaughan~\cite{MV}, each interval contains at most $2\ell_0/\log\ell_0+1\le8\ell_0/\log Q+1$ primes. Using $s\ge\eta Q$, the number of primes $p\in(Q,2Q]$ with $\|sa_p\|<\delta$ is at most
\[
\Bigl(\frac sQ+2\Bigr)\Bigl(\frac{64\delta Q^2}{s\log Q}+1\Bigr)\le\Bigl(64\delta+\frac{128\delta}\eta\Bigr)\frac Q{\log Q}+Q^{1/2}+2\le\frac Q{5\log Q}+Q^{1/2}+2 .
\]
Since $\pi(2Q)-\pi(Q)\ge Q/(2\log Q)$ for large $Q$, at least $Q/(4\log Q)$ primes in $(Q,2Q]$ have $\|sa_p\|\ge\delta$. This proves the first claim with $c(b,\eta):=c_\Lambda\delta^2/8$. The second follows from $\chi_k(x)=I(s)/I(0)$, $|I(s)|\le\sup_t|\psi(s,t)|$ and $I(0)=\PP(N=k)\ge1/(e\sqrt k)$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:general}(b)}

The formula for $s_k^2$ is Lemma~\ref{lem:window}(a),(d). For the distance apply Theorem~\ref{thm:edgeworth} with $T:=\sqrt k$. By Lemma~\ref{lem:window}(c), $\eps_1(\log M)^2\to0$ and $X\ge c'_b\sqrt{k/\log k}\ge1$. Also $X\le c_b/\eps_3\le c_b/|\gamma|\le\sqrt k$ for large $M$, since $|\gamma|\asymp_b\sqrt{\log k/k}$. For $X\le|x|\le T$ and $s:=x/\sigma_c$ we have $|s|\le C_bk\sqrt{\log k}\le Q^{3/2}$, because $Q\ge k/(2b)$, and
\[
|s|\ge\frac X{\sigma_c}=\min\Bigl\{\frac{c_b\sigma_c^2}{\Gamma_3},\ \frac1{16\max\{|a_p|:\lambda_p<2\}}\Bigr\}\ge\eta_bk\ge\eta_bQ
\]
for some $\eta_b\in(0,1]$, where the second entry is omitted if no $p\in\PL$ has $\lambda_p<2$, by Lemma~\ref{lem:window}(b) and the bound on $|a_p|$ in its proof. By Lemma~\ref{lem:high} the integral in Theorem~\ref{thm:edgeworth} is at most $2\log(T)\,e\sqrt k\,e^{-cQ/\log Q}\le1/M$. Since $\eps_1+\eps_2+\eps_3^2+\eps_4\le C_bk^{-1/2}$, we obtain
\begin{equation}\label{eq:window-edgeworth}
d\bigl(W_k/s_k,G_\gamma\bigr)\le C_bk^{-1/2}.
\end{equation}
The function $|(1-x^2)\phi(x)|$ has its maximum $\phi(0)$ at $x=0$, since at its other critical points $\pm\sqrt3$ it equals $2\phi(\sqrt3)<\phi(0)$. Hence $\sup_x|G_\gamma(x)-\Phi(x)|=|\gamma|/(6\sqrt{2\pi})$ and
\[
\dK(W_k/s_k)=\frac{|\gamma|}{6\sqrt{2\pi}}+O_b(k^{-1/2}).
\]
The first term has exact order $\sqrt{\log k/k}$, so the error is of relative order $(\log k)^{-1/2}$, and Lemma~\ref{lem:window}(c) gives the formula. If $k=o(M)$ then $\kappa^2K_3(\kappa)\to\frac{17}{36}$ by~\eqref{eq:1736} and $\kappa B(\kappa)\to\frac12$, and the constant is $\frac{17}{36}\cdot2^{3/2}/(6\sqrt{2\pi})=17/(108\sqrt\pi)$. \qed

\subsection{Proof of Theorem~\ref{thm:distance}}

\begin{lemma}[Linear scale]\label{lem:linear-scale}
Let $M\ge M_0(b)$ and $\sqrt M(\log M)^2\le k\le bM$. Put $Z_k:=(Y_k-\EE Y_k)/(e^{\mu_k}s_k)$ and $Z_k^*:=(Y_k-\EE Y_k)/(\Var Y_k)^{1/2}$. For every $\gamma'$ with $|\gamma'|\le1$,
\[
\max\bigl\{d(Z_k,G_{\gamma'}),\,d(Z_k^*,G_{\gamma'})\bigr\}\le d(W_k/s_k,G_{\gamma'})+C_bs_k .
\]
\end{lemma}

\begin{proof}
We have $Y_k=e^{\mu_k+W_k}$. Let $e_k:=\EE e^{W_k}-1=\EE(e^{W_k}-1-W_k)\ge0$. On the event $\mathcal E$ in the proof of Lemma~\ref{lem:reduction}, $W_k=G_k+\eta_k\le\sum_{\PL}|a_p|+\delta_k\le1$ for large $M$, so $e^{W_k}-1-W_k\le\frac e2W_k^2$ there. Everywhere $e^{W_k}\le e^{-\mu_k}\le C\log M$ and $|W_k|\le\Lambda(M)$. Hence $e_k\le\frac e2s_k^2+C\delta_k\log M\le Cs_k^2$. Now $\{Z_k\le x\}=\{W_k/s_k\le h(x)\}$ with $h(x):=s_k^{-1}\log(1+e_k+xs_k)$, where $h(x):=-\infty$ if the argument is not positive. As $h$ is nondecreasing,
\[
|\PP(Z_k\le x)-G_{\gamma'}(x)|\le d(W_k/s_k,G_{\gamma'})+|G_{\gamma'}(h(x))-G_{\gamma'}(x)| .
\]
For $|x|\le\log M$ we have $|h(x)-x|\le Cs_k(1+x^2)$, and since $s_k(\log M)^3\to0$ the derivative of $G_{\gamma'}$ between $x$ and $h(x)$ is at most $C(1+|x|)^3\phi(x)$, so the last term is at most $Cs_k$. For $x>\log M$ both $x$ and $h(x)$ exceed $\frac12\log M$, and for $x<-\log M$ both are below $-\frac12\log M$. In these cases both values of $G_{\gamma'}$ lie within $e^{-(\log M)^2/9}\le s_k$ of the same limit. This proves the bound for $Z_k$.

For $Z_k^*$ put $f_k:=e^{W_k}-1-W_k$ and $v_k:=e^{-\mu_k}(\Var Y_k)^{1/2}=(\Var e^{W_k})^{1/2}$. By the bounds above, $|f_k|\le2W_k^2$ on $\mathcal E$ and $|f_k|\le C\log M$ everywhere. Lemma~\ref{lem:W4} below, whose proof does not use this subsection, states that $\EE W_k^4\le C_bs_k^4$. Hence
\[
|v_k-s_k|\le(\EE f_k^2)^{1/2}\le2(\EE W_k^4)^{1/2}+C\delta_k^{1/2}\log M\le C_bs_k^2 .
\]
So $Z_k^*=aZ_k$ with $a:=s_k/v_k$ and $|a-1|\le C_bs_k\le\frac12$ for large $M$. Since $xG_{\gamma'}'(x)$ is bounded, $\sup_x|G_{\gamma'}(x/a)-G_{\gamma'}(x)|\le C_bs_k$, and the bound for $Z_k^*$ follows from the one for $Z_k$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:distance}]
Let $k=\lfloor cM\rfloor$ and $b:=c+1$. Then $\kappa=c+O(1/M)$ and $\log k=\log M+O_c(1)$.

(a) Lemma~\ref{lem:window}(c) gives $\gamma=\gamma_M(1+O_c(1/\log M))$, so $|\gamma-\gamma_M|=O_c((M\log M)^{-1/2})$. Combine this with~\eqref{eq:window-edgeworth}.

(b) By (a), $\dK(W_k/s_k)=\gamma_M/(6\sqrt{2\pi})+O_c(M^{-1/2})$, as in the previous proof. Since $s_k=O_c((M\log M)^{-1/2})$, Lemma~\ref{lem:linear-scale} with $\gamma'=\gamma_M$ transfers (a) and (b) to $Z_k$ and $Z_k^*$.

(c) For $|a-1|\le\frac14$, Taylor's formula gives $\Phi(x/a)-\Phi(x)=(1/a-1)x\phi(x)+O((a-1)^2)$ uniformly in $x$, and $\sup_x|x\phi(x)|=\phi(1)=1/\sqrt{2\pi e}$. Hence for every random variable $Z$
\begin{equation}\label{eq:rescale}
\bigl|\dK(aZ)-|a-1|\phi(1)\bigr|\le\dK(Z)+C(a-1)^2 .
\end{equation}
The first statistic is $a_1W_k/s_k$ with $a_1:=s_k\sqrt{M\log M/B(c)}=1+\frac{B_1(c)}{2B(c)\log M}+O_c((\log M)^{-2})$ by Theorem~\ref{thm:variance}, and $B_1(c)>0$. The second is $a_2Z_k$ with $a_2:=a_1e^{\mu_k}/P_M$. Here $\mu_k-\log P_M=\sum_{p\le M}|a_p|q_p^k$. The primes $p\le\sqrt M$ contribute a negligible amount by Lemma~\ref{lem:disjoint}(b), and Lemma~\ref{lem:linear} with $r=1$ and $f(x)=e^{-x}$, together with $|q_p^k-e^{-\lambda_p}|\le1/k$, shows that the sum equals $A(c)/\log M+O_c((\log M)^{-2})$. Hence
\[
a_2=1+\Bigl(A(c)+\frac{B_1(c)}{2B(c)}\Bigr)\frac1{\log M}+O_c\bigl((\log M)^{-2}\bigr).
\]
Since $\dK(W_k/s_k)$ and $\dK(Z_k)$ are $O_c(\sqrt{\log M/M})$, \eqref{eq:rescale} gives both formulas.
\end{proof}

\section{Every growing sample size}\label{sec:general}

We prove parts (a) and (c) of Theorem~\ref{thm:general}. Disjointness is not used here, and $3\le k\le bM$ until the end of Section~\ref{sec:martingale}. For $p\ne p'$ put
\[
g_{pp'}:=\Cov\bigl(\one\{p\mid X_1\},\one\{p'\mid X_1\}\bigr)=\frac{\lfloor M/(pp')\rfloor}{M-1}-\pi_p\pi_{p'},\qquad g_{pp}:=\pi_pq_p .
\]
Thus $q_{pp'}=q_pq_{p'}+g_{pp'}$. Since $M/(2p)\le\lfloor M/p\rfloor\le M/p$ for $p\le M$,
\begin{equation}\label{eq:crude}
\frac1{2p}\le\pi_p\le\frac2p,\qquad q_p\le e^{-1/(2p)},\qquad |a_p|\le\frac2p,\qquad |g_{pp'}|\le\frac4{pp'}\ (p\ne p').
\end{equation}
Also $q_{pp'}\le\min(q_p,q_{p'})\le(q_pq_{p'})^{1/2}$.

\subsection{Prime sums with exponential weights}

\begin{lemma}\label{lem:primesums}
Let $\alpha\in[\frac1{16},1]$, $k\ge2$, $\vartheta_p:=e^{-\alpha k/p}$ and $H(t):=\sum_{p<t}\vartheta_p/p$. For $e\in\{1,2,3,4\}$ and $h\in\{0,1,2\}$, with the sum over all primes and $C$ absolute,
\[
\sum_p\frac{\vartheta_p(1+H(p))^h}{p^{e+1}}\le\frac C{k^e\log k}.
\]
\end{lemma}

\begin{proof}
Let $\nu:=\lfloor\log_2k\rfloor$. By Chebyshev's bound the block $(2^n,2^{n+1}]$, $n\ge1$, contains at most $C2^n/n$ primes, and there $\vartheta_p/p\le2^{-n}e^{-\alpha k2^{-n-1}}$. So the block contributes at most $(C/n)e^{-\alpha k2^{-n-1}}$ to $H$. Blocks with $n\le\nu/2$ have $k2^{-n-1}\ge\frac12\sqrt k$ and contribute at most $C$ in total. Blocks with $n=\nu-d$, $0\le d<\nu/2$, contribute at most $(C/\nu)\sum_{d\ge0}e^{-\alpha2^{d-1}}\le C$. Hence $H(t)\le C$ for $t\le2^{\nu+1}$, and by Mertens' theorem $H(t)\le C+\log(\log t/\log k)$ for larger $t$.

The prime $2$ contributes at most $Ce^{-k/32}$ to the sum in the lemma, and the block $(2^n,2^{n+1}]$ contributes at most $(C/n)2^{-ne}e^{-\alpha k2^{-n-1}}(1+H(2^{n+1}))^h$. For $n=\nu+d$ with $d\ge0$ this is at most $Ck^{-e}(\log k)^{-1}2^{-de}(1+d)^h$. For $n=\nu-d$ with $1\le d<\nu/2$ it is at most $Ck^{-e}(\log k)^{-1}2^{de}e^{-\alpha2^{d-1}}$. The blocks with $n\le\nu/2$ contribute at most $C\log k\cdot e^{-\sqrt k/32}$. Summing over $d$ proves the lemma.
\end{proof}

\subsection{The variance}

Let $V_1$ and $V_2$ be the two sums in~\eqref{eq:var-exact}, so $s_k^2=V_1+V_2$.

\begin{lemma}\label{lem:var-general}
Let $3\le k\le bM$.
\begin{enumerate}
\item $V_1\le C/(k\log k)$ and $|V_2|\le C/(k(\log k)^2)$.
\item $V_1\ge c_b/(k\log k)$ for $k\ge k_0(b)$.
\item If $k\to\infty$ and $k=o(M)$, then $k\log k\cdot V_1\to\frac12$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By~\eqref{eq:crude}, $V_1\le\sum_pa_p^2q_p^k\le4\sum_pp^{-2}e^{-k/(2p)}$, and Lemma~\ref{lem:primesums} applies. For $p\ne p'$ the mean value theorem gives
\[
\bigl|q_{pp'}^k-(q_pq_{p'})^k\bigr|\le k|g_{pp'}|(q_pq_{p'})^{(k-1)/2}\le\frac{4k}{pp'}e^{-k/(6p)}e^{-k/(6p')},
\]
using $(k-1)/4\ge k/6$. Hence $|V_2|\le16k\bigl(\sum_pp^{-2}e^{-k/(6p)}\bigr)^2\le C/(k(\log k)^2)$.

(b) Let $Q:=\frac12\min(k,M)\ge k/(2b)$. Let $p\in(Q,2Q]$. If $k\le M$, then $k/2<p\le k$, so $M/(2k)\le\lfloor M/k\rfloor\le m_p<2M/k$ and $k\pi_p=km_p/(M-1)\in[\frac12,3]$. If $k>M$, then $m_p=1$ and $k\pi_p=k/(M-1)\in(1,2b]$. In both cases $q_p^k(1-q_p^k)\ge c_b$ for $k\ge k_0(b)$, so $V_1\ge c_b\sum_{Q<p\le2Q}p^{-2}\ge c'_b/(k\log k)$.

(c) Fix $\Delta\ge2$. The primes $p\le k/\Delta$ and $p>k\Delta$ contribute at most
\begin{align*}
4\sum_{p\le k/\Delta}\frac{e^{-k/(2p)}}{p^2}&\le4e^{-\Delta/4}\sum_p\frac{e^{-k/(4p)}}{p^2}\le\frac{Ce^{-\Delta/4}}{k\log k}
\qquad\text{and}\\
\sum_{p>k\Delta}\frac{4k\pi_p}{p^2}&\le8k\sum_{p>k\Delta}\frac1{p^3}\le\frac C{\Delta^2k\log k}.
\end{align*}
For $k/\Delta<p\le k\Delta$ we have $|k\pi_p-k/p|\le2k/M$ and $|q_p^k-e^{-k\pi_p}|\le k\pi_p^2\le4\Delta^2/k$, so $q_p^k(1-q_p^k)=v(k/p)+o(1)$ uniformly, with $v(x)=e^{-x}(1-e^{-x})$, and $a_p^2\sim p^{-2}$. By the prime number theorem and the substitution $t=k/x$,
\[
\sum_{k/\Delta<p\le k\Delta}\frac{v(k/p)}{p^2}=(1+o(1))\int_{k/\Delta}^{k\Delta}\frac{v(k/t)\,dt}{t^2\log t}=\frac{1+o(1)}{k\log k}\int_{1/\Delta}^{\Delta}v(x)\,dx .
\]
Since $\int_0^\infty v(x)\,dx=\frac12$, letting $M\to\infty$ and then $\Delta\to\infty$ proves (c).
\end{proof}

Lemma~\ref{lem:var-general} gives the statements about $s_k^2$ in Theorem~\ref{thm:general}(a).

\subsection{Martingale increments}\label{sec:martingale}

Let $L_0:=1$, let $\F_i:=\sigma(X_1,\dots,X_i)$, with $\F_0$ trivial, and $D_i:=\EE[\log Y_k\mid\F_i]-\EE[\log Y_k\mid\F_{i-1}]$, so $W_k=\sum_{i=1}^kD_i$. We have $\EE[\one\{p\mid L_k\}\mid\F_i]=1-\one\{p\nmid L_i\}q_p^{k-i}$, and $p\nmid L_i$ means that $p\nmid L_{i-1}$ and $p\nmid X_i$. Hence
\begin{equation}\label{eq:doob}
D_i=\sum_{p\le M,\;p\nmid L_{i-1}}a_pq_p^{k-i}\bigl(\one\{p\mid X_i\}-\pi_p\bigr).
\end{equation}
Let $U_i:=\EE[D_i^2\mid\F_{i-1}]$. In this subsection $\vartheta_p:=e^{-k/(16p)}$, and $H$ is as in Lemma~\ref{lem:primesums} with $\alpha=\frac1{16}$. Note that $q_p^{(k-2)/4}\le e^{-(k-2)/(8p)}\le\vartheta_p$ for $k\ge4$.

\begin{lemma}\label{lem:fourth}
For $4\le k\le bM$, $\sum_{i=1}^k\EE D_i^4\le C/(k^3\log k)$.
\end{lemma}

\begin{proof}
Given $\F_{i-1}$ we have $D_i=\Upsilon_i-\EE[\Upsilon_i\mid\F_{i-1}]$ with $\Upsilon_i:=\sum_{p\nmid L_{i-1}}a_pq_p^{k-i}\one\{p\mid X_i\}$, so $\EE D_i^4\le16\,\EE\Upsilon_i^4$. Expanding and using that $X_i$ is independent of $\F_{i-1}$,
\[
\EE\Upsilon_i^4=\sum_{p_1,\dots,p_4}\ \prod_{l=1}^4a_{p_l}q_{p_l}^{k-i}\cdot\PP(p_l\nmid L_{i-1}\ \forall l)\,\PP(p_l\mid X_i\ \forall l).
\]
Let $T$ be the set of distinct primes among $p_1,\dots,p_4$, with multiplicities $e_p\ge1$. Then $\PP(p\mid X_i\ \forall p\in T)\le2\prod_{p\in T}p^{-1}$, and $\PP(p\nmid L_{i-1}\ \forall p\in T)=q_T^{i-1}\le\prod_{p\in T}q_p^{(i-1)/4}$, because $q_T\le\min_{p\in T}q_p$ and $|T|\le4$. Since $e_p(k-i)+(i-1)/4\ge(k-1)/4$, the factor attached to $p\in T$ is at most $2^{e_p}p^{-e_p-1}\vartheta_p$. By Lemma~\ref{lem:primesums},
\[
\EE D_i^4\le C\sum_{r=1}^4\ \sum_{e_1+\dots+e_r=4}\ \prod_{l=1}^r\Bigl(\sum_p\frac{\vartheta_p}{p^{e_l+1}}\Bigr)\le C\sum_{r=1}^4\frac1{k^4(\log k)^r}\le\frac C{k^4\log k}.
\]
Sum over $i$.
\end{proof}

\begin{lemma}\label{lem:quadvar}
For $4\le k\le bM$, $\Var\bigl(\sum_{i=1}^kU_i\bigr)\le C/(k^3\log k)$.
\end{lemma}

\begin{proof}
By~\eqref{eq:doob},
\[
f:=\sum_{i=1}^kU_i=\sum_{p,p'}a_pa_{p'}g_{pp'}\sum_{i=1}^k(q_pq_{p'})^{k-i}\one\{p\nmid L_{i-1},\,p'\nmid L_{i-1}\},
\]
where $p=p'$ is included. This is a function of the independent variables $X_1,\dots,X_k$. For $1\le j\le k$ let $f_{(j)}$ be obtained from $f$ by deleting the $j$th draw, that is, by replacing the indicator with $\one\{p,p'\nmid X_l\text{ for all }l<i,\ l\ne j\}$. Since $f_{(j)}$ does not depend on $X_j$, the Efron--Stein inequality~\cite[Thm.~3.1]{BLM} gives $\Var f\le\sum_j\EE(f-f_{(j)})^2$.

The indicator for $(p,p')$ and $i$ changes only if $i>j$ and $p\mid X_j$ or $p'\mid X_j$. By symmetry
\[
|f-f_{(j)}|\le2\sum_p\one\{p\mid X_j\}R_p,\qquad R_p:=|a_p|\sum_{p'}|a_{p'}||g_{pp'}|\Delta_{pp'},
\]
with $\Delta_{pp'}:=\sum_{i=j+1}^k(q_pq_{p'})^{k-i}\one\{p,p'\nmid X_l\text{ for }l<i,\ l\ne j\}$. The variables $R_p$ do not depend on $X_j$, so with $\PP(p\mid X_j)\le2/p$ and $\PP(p\mid X_j,\,p'\mid X_j)\le2/(pp')$ for $p\ne p'$,
\[
\EE(f-f_{(j)})^2\le8\sum_p\frac{\|R_p\|_2^2}p+8\Bigl(\sum_p\frac{\|R_p\|_2}p\Bigr)^2 .
\]
By Minkowski's inequality and $q_{pp'}\le(q_pq_{p'})^{1/2}$, with $q_{pp}:=q_p$,
\[
\|\Delta_{pp'}\|_2\le\sum_{i>j}(q_pq_{p'})^{k-i}q_{pp'}^{(i-2)/2}\le(q_pq_{p'})^{(k-2)/4}\sum_{i\le k}(q_pq_{p'})^{3(k-i)/4}\le3\min(p,p')\,\vartheta_p\vartheta_{p'},
\]
because $1-(q_pq_{p'})^{3/4}\ge\frac34(1-q_pq_{p'})\ge\frac34\max(\pi_p,\pi_{p'})\ge3/(8\min(p,p'))$. With~\eqref{eq:crude} and $g_{pp}\le2/p$,
\[
\|R_p\|_2\le\frac{6\vartheta_p}p\Bigl(\frac4p+\frac8p\sum_{p'\ne p}\frac{\min(p,p')\vartheta_{p'}}{p'^2}\Bigr)\le\frac{C\vartheta_p}{p^2}\Bigl(1+H(p)+p\sum_{n>p}n^{-2}\Bigr)\le\frac{C\vartheta_p(1+H(p))}{p^2}.
\]
Lemma~\ref{lem:primesums} with $(e,h)=(4,2)$ and $(2,1)$ gives $\EE(f-f_{(j)})^2\le C/(k^4\log k)$. Sum over $j$.
\end{proof}

\begin{lemma}\label{lem:W4}
There is $k_0(b)$ such that $\EE W_k^4\le C_bs_k^4$ for $k_0(b)\le k\le bM$.
\end{lemma}

\begin{proof}
Let $S_0:=0$ and $S_i:=D_1+\dots+D_i$, so $S_k=W_k$. Since $\EE[D_i\mid\F_{i-1}]=0$ and $4|S_{i-1}D_i^3|\le2S_{i-1}^2D_i^2+2D_i^4$,
\[
\EE S_i^4-\EE S_{i-1}^4\le8\,\EE S_{i-1}^2U_i+3\,\EE D_i^4 .
\]
Sum over $i$. By the Cauchy--Schwarz inequality and Doob's maximal inequality in $L^4$,
\[
\sum_{i=1}^k\EE S_{i-1}^2U_i\le\EE\Bigl(\max_{i\le k}S_i^2\sum_{i=1}^kU_i\Bigr)\le\frac{16}9\bigl(\EE W_k^4\bigr)^{1/2}\Bigl(\EE\Bigl(\sum_{i=1}^kU_i\Bigr)^2\Bigr)^{1/2}.
\]
So $\EE W_k^4\le\frac{128}9(\EE W_k^4)^{1/2}(\EE(\sum_iU_i)^2)^{1/2}+3\sum_i\EE D_i^4$. All moments are finite, and the first term is at most $\frac12\EE W_k^4+C\,\EE(\sum_iU_i)^2$. Hence $\EE W_k^4\le C\,\EE(\sum_iU_i)^2+6\sum_i\EE D_i^4$. Here $\EE\sum_iU_i=s_k^2$, so Lemmas~\ref{lem:fourth} and~\ref{lem:quadvar} bound the right side by $Cs_k^4+C/(k^3\log k)$, and Lemma~\ref{lem:var-general} gives $s_k^4\ge c_b/(k\log k)^2$ for $k\ge k_0(b)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:general}\textup{(a)}]
Heyde and Brown~\cite{HB} proved that a martingale difference sequence $(Z_i,\F_i)_{i\le n}$ with finite fourth moments and $\sum_i\EE Z_i^2=1$ satisfies
\[
\dK\Bigl(\sum_{i\le n}Z_i\Bigr)\le C\Bigl(\sum_{i\le n}\EE Z_i^4+\EE\Bigl(\sum_{i\le n}\EE[Z_i^2\mid\F_{i-1}]-1\Bigr)^2\Bigr)^{1/5}.
\]
Apply this to $Z_i:=D_i/s_k$. Since $\EE\sum_iU_i=\sum_i\EE D_i^2=s_k^2$, Lemmas~\ref{lem:var-general},~\ref{lem:fourth} and~\ref{lem:quadvar} bound the quantity in parentheses, for $k\ge k_0(b)$, by
\[
\frac{\sum_i\EE D_i^4+\Var(\sum_iU_i)}{s_k^4}\le\frac C{k^3\log k}\cdot C_b(k\log k)^2=C_b\frac{\log k}k .\qedhere
\]
\end{proof}

\subsection{A fixed number of draws}

\begin{proof}[Proof of Theorem~\ref{thm:general}\textup{(c)}]
Let $(\beta_p)_p$ be independent with $\PP(\beta_p=1)=1-(1-1/p)^k$ and $\PP(\beta_p=0)=(1-1/p)^k$, and put $F:=\sum_p\beta_pa_p$. We show that $\log Y_k\to F$ in law together with the first two moments.

Fix $z\ge2$. Each residue class modulo $\prod_{p\le z}p$ has probability $\prod_{p\le z}p^{-1}+O_z(1/M)$ under $X_1$, so $(\one\{p\mid X_1\})_{p\le z}$ converges in law to independent Bernoulli variables with parameters $1/p$. As $\one\{p\mid L_k\}=\max_{i\le k}\one\{p\mid X_i\}$, the bounded variable $\sum_{p\le z}a_p\one\{p\mid L_k\}$ converges in law, with all moments, to $\sum_{p\le z}a_p\beta_p$. For the rest, $\PP(p\mid L_k)\le2k/p$ and $\PP(p\mid L_k,\,p'\mid L_k)\le6k^2/(pp')$ for $p\ne p'$ give
\[
\EE\Bigl(\sum_{z<p\le M}|a_p|\one\{p\mid L_k\}\Bigr)^2\le24k^2\Bigl(\sum_{p>z}p^{-2}\Bigr)^2+8k\sum_{p>z}p^{-3}\longrightarrow0\qquad(z\to\infty)
\]
uniformly in $M$, and the same bound holds for $\sum_{p>z}|a_p|\beta_p$. This proves the claim.

Hence $s_k^2\to\Var F\ge a_2^2\Var\beta_2>0$, and $W_k/s_k$ converges in law to $(F-\EE F)/(\Var F)^{1/2}$. Since $F\le0$, this limit is at most $-\EE F/(\Var F)^{1/2}<\infty$.
\end{proof}

\section{Numerical values}\label{sec:numerics}

The proofs do not depend on this section. To five digits, $B(1)=0.42546$, $B_1(1)=0.11318$ and $K_3(1)=0.59652$. Table~\ref{tab:values} compares the theorems with numerical values at $k=M$. For $M=1000$ the variance is computed from~\eqref{eq:var-exact} with all pairs of primes. For larger $M$ only the primes with $m_p\le70$ are kept. An omitted prime is missing from $L_k$ with probability at most $e^{-71}$, and $\sum_{p\le M}|a_p|\le\log M$, so the omitted part of $s_k^2$ is at most $e^{-71}(\log M)^2$.

The distances are numerical estimates without a certified error bound. We invert the transform in~\eqref{eq:inversion} and~\eqref{eq:psi} numerically, keeping the primes $p>\sqrt M$ with $\lambda_p<45$ and truncating $|x|$ and $|t|\sqrt k$ at $11$ for $M\le10^4$ and at $9$ for $M=10^5$. The table shows the largest value of $|\PP(W_k/s_k\le x)-\Phi(x)|$ found on the points of $[-4,4]$ with spacing $0.05$ and on the points of $[-0.1,0.1]$ with spacing $0.0005$. As a separate check for $M=1000$, $4\times10^5$ direct simulations of $W_k$ gave an empirical distribution function within $0.0011$ of the computed one on the first set of points, which is within the sampling error. The programs are ancillary files.

\begin{table}[!ht]
\centering
\caption{Numerical values at $k=M$ and the predictions of Theorems~\ref{thm:variance} and~\ref{thm:distance}(b). The distance was estimated for $M\le10^5$.}
\label{tab:values}
\smallskip
\small
\begin{tabular}{rcccc}
\toprule
$M$ & $M\log M\cdot s_k^2$ & $B+B_1/\log M$ & estimated $\dK(W_k/s_k)$ & leading term\\
\midrule
$10^3$ & 0.4277 & 0.4418 & 0.01108 & 0.01188\\
$10^4$ & 0.4354 & 0.4377 & 0.00409 & 0.00434\\
$10^5$ & 0.4349 & 0.4353 & 0.00146 & 0.00153\\
$10^6$ & 0.4333 & 0.4337 &  & \\
$10^7$ & 0.4325 & 0.4325 &  & \\
$10^8$ & 0.4317 & 0.4316 &  & \\
\bottomrule
\end{tabular}
\end{table}

Figure~\ref{fig:error} shows the computed error curves. By Theorem~\ref{thm:distance}(a), $\gamma_M^{-1}\bigl(\PP(W_k/s_k\le x)-\Phi(x)\bigr)$ tends to $\frac16(1-x^2)\phi(x)$ uniformly in $x$, with an error $O((\log M)^{-1/2})$.

\begin{figure}[!ht]
\centering
\includegraphics[width=0.68\linewidth]{figures/error_curves.pdf}
\caption{Computed $\gamma_M^{-1}(\PP(W_k/s_k\le x)-\Phi(x))$ at $k=M$, and its limit $\frac16(1-x^2)\phi(x)$.}
\label{fig:error}
\end{figure}

\section{Further questions}\label{sec:questions}

\begin{enumerate}[label=\arabic*., leftmargin=2em]
\item For $k\to\infty$ with $k<\sqrt M(\log M)^2$ we have only the bound $(\log k/k)^{1/5}$. When $k=o(\sqrt M)$ any two primes of order $k$ divide a uniform draw nearly independently, which suggests that $\dK(W_k/s_k)\sim\frac{17}{108\sqrt\pi}\sqrt{\log k/k}$ for every $k\to\infty$ with $k=o(M)$. A proof needs a substitute for the disjoint cells.
\item When $k/M\to\infty$ we expect the variance to be carried by the primes in $(M/2,M]$. The expected number of these that are missing from $L_k$ is $\bigl(\pi(M)-\pi(M/2)\bigr)\bigl(1-\frac1{M-1}\bigr)^k$, which is asymptotic to $Me^{-k/M}/(2\log M)$ when $k=o(M^2)$. One expects a normal limit as long as this number tends to infinity. When it converges to a positive constant, the number of missing primes should have a Poisson limit, and $M\log(Y_k/P_M)$ should have a compound Poisson limit, because a missing prime $p$ contributes about $M/p$.
\item The urn representation holds for every sampling law on $\{2,\dots,M\}$, but the cell probabilities and Lemma~\ref{lem:high} use uniformity. For which laws does the distance to normality keep the order $\sqrt{\log M/M}$?
\item The urn representation also applies to $\sum_{p\mid L_k}f(p)$ for other weights $f$, for instance to $\log(\sigma(R_k)/R_k)$, where $R_k$ is the product of the primes dividing $L_k$ and $\sigma$ is the sum of divisors. For which $f$ does an analogue of Lemma~\ref{lem:high} hold?
\end{enumerate}

\end{document}